\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\definecolor{ink}{HTML}{193452}
\definecolor{jade}{HTML}{00685D}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,unicode]{hyperref}
\usepackage{bookmark}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\EU}{\mathbb E_{\!U}}
\newcommand{\EW}{\mathbb E_{\!w}}
\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathcal R}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Kites and centered cocircular configurations]{A certified kite calculation and a comparison on the circle for planar central configurations}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}
\subjclass[2020]{Primary 70F10, 70F15. Secondary 65G30}
\keywords{n-body problems, central configurations, celestial mechanics, concave kites, cocircular configurations}
\hypersetup{pdfauthor={Kefeng Liu and Yangshanshan Liu},
pdftitle={A certified kite calculation and a comparison on the circle for planar central configurations},
pdfsubject={Problems 11 and 12 of Albouy, Cabral and Santos}}

\begin{document}

\begin{abstract}
We revisit Problems 11 and 12 of Albouy, Cabral and Santos. For four equal masses we give a two-variable interval proof of a special case of the single-axis classification of Huangfu and Shen. For each force exponent $|A-3|\le10^{-6}$ there is exactly one shape with just one reflection, up to similarities including reflections and permutations of the masses. The two shape equations have a nonsingular Jacobian. For positive masses on a circle centered at their center of mass, we revisit Wu's classification for $A\ge2$. In the Newtonian case a termwise rational estimate closes the half-line comparison with a strict margin. We give the details for this case and identify the results of Wu needed for the full range of exponents.
\end{abstract}

\maketitle

\section{Introduction}

In the planar $n$-body problem, let $q_i\in\R^2$ be the distinct positions of bodies of masses $m_i>0$. Write $r_{ij}=|q_i-q_j|$, $M=\sum_i m_i$ and $c=M^{-1}\sum_i m_iq_i$. We consider the equations of motion
\[
 m_i\ddot q_i=\nabla_{q_i} U,\qquad
 U=\sum_{i<j}m_im_j V_s(r_{ij}),\qquad
 V_s(r)=\begin{cases}
 r^{-s}/s,&s>0,\\
 -\log r,&s=0.
 \end{cases}
\]
A configuration is \emph{central} if the accelerations are proportional to the displacements toward the center of mass, with a common factor $\lambda$. Using Hampton's force exponent $A$ \cite{Ham19} and the exponent $a$ of Albouy, Cabral and Santos \cite[p.~373]{ACS12}, we obtain
\begin{equation}\tag{CC}\label{CC}
 \sum_{j\ne i}m_j r_{ij}^{-A}(q_i-q_j)=\lambda(q_i-c),
 \qquad A=-2a,\quad s=A-2 .
\end{equation}
The logarithmic and Newtonian cases correspond to $A=2$ and $A=3$, respectively. Taking the scalar product of the $i$th equation with $m_i(q_i-c)$ and summing gives
\[
 \lambda\sum_i m_i|q_i-c|^2
   =\sum_{i<j}m_im_j r_{ij}^{2-A}>0 .
\]
Thus a central configuration rotates rigidly about $c$ with angular speed $\sqrt{\lambda}$ to give a relative equilibrium. A dilation by a factor $\rho>0$ replaces $\lambda$ by $\rho^{-A}\lambda$.

We identify shapes up to similarities of the plane, including reflections, and relabelings of equal masses. By a symmetry we mean a Euclidean isometry that preserves the set of points and their masses. In Problem~11 of \cite{ACS12}, one prescribes a reflection axis and asks for uniqueness with no further symmetry on an interval containing $a=-3/2$. We can fix the axis by a rigid motion. Huangfu and Shen~\cite[Cor.~1.2]{HS26} give uniqueness for every $A>2$. Our aim here is to certify the two possible reflection-symmetric concave shapes near the Newtonian value and distinguish their symmetries directly.

\begin{theorem}[Problem 11]\label{thm:kite}
For every $A$ with $|A-3|\le10^{-6}$, four equal positive masses have exactly one planar central configuration, up to the above equivalence, whose symmetry group consists of the identity and one reflection. It is a concave kite. After fixing the axis, position and scale, the two shape equations \eqref{kite} have a nonsingular Jacobian at this solution.
\end{theorem}

A configuration is \emph{centered cocircular} if all the bodies lie on a circle centered at $c$. For $a\le-1$, Problem~12 of \cite{ACS12} asks whether any such configuration other than the equal-mass regular polygon can satisfy \eqref{CC}. The following classification is due to Wu~\cite[Thm.~1.1]{Wu26b}. We use his convention for the potential exponent, denoted here by $s$.

\begin{theorem}[Problem 12, Wu]\label{thm:circle}
Let $n\ge3$ and $A\ge2$. Suppose that the $n$ bodies have positive masses and lie on a circle centered at their center of mass. They satisfy \eqref{CC} if and only if the masses are equal and the points form a regular $n$-gon.
\end{theorem}

\subsection*{Two proofs and their scope}
The two problems illustrate different uses of symmetry in a uniqueness argument. In the first we prescribe a reflection and must discard a root with extra symmetries. In the second we deduce rotational symmetry from the radial and tangential equations. The proofs are independent.

Hampton~\cite[\S3.2 and Thm.~5]{Ham19} gives the Morse polynomial $6+24t+20t^2$ for $A\ge3$. Its coefficients count labeled configurations modulo rotations and do not directly count the shapes in Theorem~\ref{thm:kite}. Huangfu and Shen~\cite[Thms.~1.1, 1.3 and Cor.~1.2]{HS26} treat $2<A\le3$ and combine the two ranges. Our interval in Section~\ref{sec:kite} straddles $3$. Its endpoints are chosen for the certificate. We test only the two-variable Jacobian, without drawing conclusions about the full Hessian.

For Theorem~\ref{thm:circle}, Section~\ref{sec:circle} gives direct proofs for $s=0$, $n\le4$, a row-sum condition and a prescribed regular polygon. Section~\ref{sec:newton} follows Wu's Newtonian argument \cite{Wu26a,Wu26b}. Its last step uses a rational estimate with an explicit deficit in Lemma~\ref{lem:deficit}. Sections~\ref{sec:comp} and~\ref{sec:range} explain the comparisons and the additional results from \cite{Wu26b} that give the full classification.

\section{Four equal masses with a single reflection}\label{sec:kite}

Throughout this section $|A-3|\le10^{-6}$ and the common mass is scaled to one. We first prove the geometric fact needed to reduce Problem~11 to the concave case.

\begin{lemma}\label{lem:twoaxes}
If the four points are in strictly convex position and a reflection preserves a central configuration of these four equal masses, then there is a second reflection axis.
\end{lemma}

\begin{proof}
A reflection either exchanges two pairs of vertices or fixes two vertices. In the first case choose coordinates $(\pm a,h)$ and $(\pm b,0)$ with $a,b,h>0$. Put $u=((a-b)^2+h^2)^{-A/2}$ and $v=((a+b)^2+h^2)^{-A/2}$. The vertical equation at height $h$ gives $\lambda=2(u+v)$. The horizontal equations at the two right-hand vertices are
\begin{align*}
 2a(2a)^{-A}+(a-b)u+(a+b)v&=\lambda a,\\
 2b(2b)^{-A}+(b-a)u+(a+b)v&=\lambda b .
\end{align*}
Subtracting gives $a(2a)^{-A}-b(2b)^{-A}=(a-b)v$. Since $t(2t)^{-A}$ is strictly decreasing for $t>0$, we have $a=b$. The line at height $h/2$ is a second axis.

In the second case the two fixed vertices lie on opposite sides of the line through the exchanged pair, by strict convexity. Write the vertices as $(\pm1,0),(0,x),(0,-z)$ with $x\ge z>0$, and put
\[
 d=x+z,\quad D=2^{-A},\quad u=(1+x^2)^{-A/2},\quad v=(1+z^2)^{-A/2}.
\]
The horizontal equation gives $\lambda=2D+u+v$. Subtracting the vertical equation at a base vertex from those on the axis yields
\[
 2x(D-u)=d(d^{-A}-v),\qquad 2z(D-v)=d(d^{-A}-u).
\]
If $d^{-A}\ge u$, the second identity gives $D\ge v$ and hence $z\ge\sqrt3$, contrary to $d^2\le1+x^2$. Thus $d^2>1+x^2$. If $x>z$, then $A\ge2$ gives
\[
 \frac{v-u}{v}
 =1-\left(\frac{1+z^2}{1+x^2}\right)^{A/2}
 \ge \frac{x^2-z^2}{1+x^2}>\frac{x-z}{d}.
\]
Subtracting the two identities now gives
\[
 0=(x-z)(2D-u-v)+2d(v-u)>(x-z)(2D+v-u)>0 .
\]
Consequently $x=z$ and the base line is a second axis.
\end{proof}
\subsection{Reduction to a concave kite}

For a collinear configuration take the center of mass as origin and normalize $\lambda=1$. On $t_1<t_2<t_3<t_4$ the function
\[
 \tfrac12\sum_i t_i^2+\frac1{A-2}\sum_{i<j}(t_j-t_i)^{2-A}
\]
is strictly convex and invariant under $t_i\mapsto-t_{5-i}$. The point satisfying \eqref{CC} is a critical point and hence is fixed by this involution. The perpendicular through the origin gives a second reflection axis. If exactly three points are collinear, the projections of their equations onto a common normal force the three distances to the fourth point to be equal. A line cannot meet a circle in three distinct points.

By Lemma~\ref{lem:twoaxes}, the only remaining possibility is that one point lies strictly inside the triangle formed by the other three. The reflection fixes the interior point and one vertex, interchanging the other two. Up to similarity, the configuration has the form
\[
 (-1,0),\quad(1,0),\quad(0,x),\quad(0,y),\qquad 0<y<x .
\]
Write $d=x-y$, $D=2^{-A}$, $u=(1+x^2)^{-A/2}$, $v=(1+y^2)^{-A/2}$ and $t=d^{1-A}$. The horizontal equation at the right base vertex gives $\lambda=2D+u+v$. Let $R_x,R_y,R_0$ be the vertical components of the left side of \eqref{CC} minus the right side at the two axial points and at a base point. Then
\[
 R_x-R_0=3xu+yv+t-\lambda x=-f,\qquad
 R_y-R_0=xu+3yv-t-\lambda y=g.
\]
Thus the two equations are
\begin{equation}\label{kite}
 f=2x(D-u)-t+dv=0,\qquad
 g=2y(v-D)-t+du=0 .
\end{equation}
Conversely, these equations make all four vertical residuals equal. Their sum is zero, so \eqref{kite} is equivalent to \eqref{CC} in these coordinates.

Since $d<\sqrt{1+x^2}$, we have $t>du$. Thus $g=0$ gives $v>D$ and $y<\sqrt3$. If $x\le\sqrt3$, then $f=0$ gives $t\le dv$ and hence $1<\sqrt{1+y^2}\le d<x\le\sqrt3$. If $x>\sqrt3$, then $t>dv$ and $d<\sqrt{1+y^2}<2$. In both cases $1<x<4$ and $d<2$. Moreover,
\[
 t=2y(v-D)+du\le \frac{2y}{1+y^2}+2\le3 .
\]
As $A>2$, this implies $d>1/4$. It therefore suffices to search the part of $[1,4]\times[0,2]$ where $1/4\le d\le2$.

\subsection{Uniform bounds for the equations and their derivatives}

Set $F=(f,g)^t$ and $J=F'$, with the derivative taken at fixed $A$. Writing $u_x=-Axu/(1+x^2)$, $v_y=-Ayv/(1+y^2)$ and $h=(A-1)t/d$, we have
\[
 J=\begin{pmatrix}
 2(D-u)-2xu_x+h+v&-h-v+dv_y\\
 h+u+du_x&2(v-D)+2yv_y-h-u
 \end{pmatrix}.
\]
We evaluate the functions only on boxes with $d\ge1/16$ throughout. Each of the bases $r=2,\sqrt{1+x^2},\sqrt{1+y^2},d$ belongs to $[1/16,16]$. Thus $|\log r|<3$ and $|(3-A)\log r|\le3\cdot10^{-6}$. The bound $e^z\le(1-z)^{-1}$ for $0\le z<1$ gives
\begin{equation}\label{power}
 1-4\cdot10^{-6}\le r^{3-A}\le1+4\cdot10^{-6}.
\end{equation}
For $u,v,D$ we multiply $r^{-3}$ by this interval, and for $t$ we multiply $d^{-2}$ by the same interval. These enclosures hold simultaneously for every real exponent in the interval of Theorem~\ref{thm:kite}.

\subsection{Exclusion outside two boxes}

The boxes that remain to be examined separately are
\begin{align*}
 B_1&=[1.73180,1.73230]\times[0.57710,0.57760],\\
 B_2&=[1.81700,1.81750]\times[0.65013,0.65063].
\end{align*}
Start with $[1,4]\times[0,2]$. For each box $B$ let $z_0$ be its midpoint rounded down coordinatewise to the grid in Section~\ref{sec:cert}. Put $\Delta=B-z_0$ and let $\mathcal J$ be the interval matrix obtained from the formula for $J$. Apply the following tests in order, stopping at the first one that succeeds. A vector interval excludes zero if some component excludes zero.
\begin{center}
\begin{tabular}{lr}
\toprule
Stopping criterion & Terminal boxes\\
\midrule
$d(B)\cap[1/4,2]=\varnothing$&17\\
$B\subset\operatorname{int}B_1$ or $B\subset\operatorname{int}B_2$&7\\
$0\notin F(B)$&165\\
$0\notin F(z_0)+\mathcal J\Delta$&14\\
$0\notin\operatorname{adj}(\mathcal J)F(z_0)+\det(\mathcal J)\Delta$&81\\
\bottomrule
\end{tabular}
\end{center}
Use the last three tests only when $\inf d(B)\ge1/16$. Indeed, a zero $z$ in $B$ would satisfy
\[
 F(z_0)+J_*(z-z_0)=0,\qquad
 J_*=\int_0^1 J(z_0+\tau(z-z_0))\dd\tau\in\mathcal J .
\]
Multiplication by $\operatorname{adj}(J_*)$ proves the validity of the last test even if the interval determinant contains zero. If no test succeeds, bisect the longer side, choosing the $x$-side in a tie. Include the dividing point in both halves. The subdivision has $284$ terminal boxes and maximum depth $30$, with the initial box at depth zero. Every possible zero lies in $B_1$ or $B_2$. The seven leaves in the second row are passed to the local tests below. The remaining $277$ leaves exclude zeros.
\subsection{Existence and uniqueness in each box}

For fixed $A$ let $z_i$ be the center of $B_i$ and let $N_i=J(z_i)^{-1}$. The last two columns give upper bounds. The matrix norm is the maximum absolute row sum.
\begin{center}
\begin{tabular}{cccc}
\toprule
Box & Enclosure of $\det J(B_i)$ & $\sup_{B_i}\|I-N_iJ\|_\infty$
 & $\|N_iF(z_i)\|_\infty$\\
\midrule
$B_1$&$[0.204,0.249]$&$0.134$&$0.000150$\\
$B_2$&$[-0.227,-0.185]$&$0.146$&$0.000175$\\
\bottomrule
\end{tabular}
\end{center}
Both boxes have radius $r_0=0.00025$ in the maximum norm. Since $0.000175+0.146r_0<r_0$, the map $z\mapsto z-N_iF(z)$ is a contraction from $B_i$ into its interior. It has exactly one fixed point, which is a zero of $F$. The determinant bounds show that both zeros are simple.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.52cm,y=1.52cm,every node/.style={font=\small}]
\draw[ink,semithick](-1,0)--(1,0)--(0,1.73205)--cycle;
\draw[jade,dashed] (0,-.12)--(0,1.89) (-1,0)--(.5,.866025) (1,0)--(-.5,.866025);
\foreach \x/\y in {-1/0,1/0,0/1.73205,0/.57735}{\fill[ink] (\x,\y) circle(2.4pt);}
\node[below,ink] at (0,-.14) {Three axes};
\begin{scope}[xshift=6.0cm]
\draw[ink,semithick](-1,0)--(1,0)--(0,1.8172394)--cycle;
\draw[jade,dashed] (0,-.12)--(0,1.98);
\foreach \x/\y in {-1/0,1/0,0/1.8172394,0/.65037847}{\fill[ink] (\x,\y) circle(2.4pt);}
\node[right,jade] at (.03,1.8172394){$(0,x)$};
\node[right,jade] at (.01,.65037847){$(0,y)$};
\node[below,ink] at (0,-.14) {One axis};
\end{scope}
\end{tikzpicture}
\caption{The roots in $B_1$ (left) and $B_2$ (right) at $A=3$. The base is $(\pm1,0)$. Dashed lines mark the reflection axes.}\label{fig:kites}
\end{figure}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:kite}]
The zero in $B_1$ is $(\sqrt3,1/\sqrt3)$. It gives an equilateral triangle with a fourth body at its center, a configuration with three reflection axes for every $A$ under consideration. In $B_2$ we have $x>\sqrt3$, so the outer triangle is isosceles and non-equilateral. Its only nonidentity symmetry is reflection in the given axis, which fixes the interior point as well (Figure~\ref{fig:kites}). This gives the unique shape in the theorem. In the original exponent the interval is
\[
 -\frac32-5\cdot10^{-7}\le a\le-\frac32+5\cdot10^{-7}.
\]
The nondegeneracy assertion concerns only the Jacobian of \eqref{kite}.
\end{proof}

\subsection{Interval arithmetic and the Newtonian root}\label{sec:cert}

All interval endpoints lie on the grid with denominator $B_0=10^{18}$. Represent an interval by an integer pair $[l,r]$, in units of $1/B_0$. For multiplication take the minimum and maximum of the four endpoint products, divide by $B_0$ and round down and up, respectively. For $l>0$, the reciprocal and square root are enclosed by the pairs
\[
 \left[\left\lfloor\frac{B_0^2}{r}\right\rfloor,
       \left\lceil\frac{B_0^2}{l}\right\rceil\right],\qquad
 \left[\left\lfloor\sqrt{B_0l}\right\rfloor,
       1+\left\lfloor\sqrt{B_0r}\right\rfloor\right].
\]
Use negation for the reciprocal of an entirely negative interval and multiply by the reciprocal for division. If $P_0$ denotes the interval in \eqref{power}, evaluate $u$ as $P_0/((1+x^2)\sqrt{1+x^2})$, and similarly for $v$. Use $D=P_0/8$ and $t=P_0/(d\,d)$. For $N_i$ divide each entry of the adjugate at $z_i$ by the determinant there. Evaluate products, sums and differences in the displayed order. This procedure uses integer arithmetic throughout, including the integer square roots.

The computer-assisted subdivision is a binary tree with $284$ leaves and hence $2\cdot284-1=567$ nodes. Both the subdivision and the contractions on $B_1$ and $B_2$ use \eqref{power} on the full exponent interval.

Finally set $A=3$ and $P_0=[1,1]$. The single-axis solution satisfies
\begin{align*}
 1.8172393947238&<x<1.8172393947239,\\
 0.6503784729520&<y<0.6503784729521 .
\end{align*}
Indeed, applying the same contraction test to the closure of this box gives a Lipschitz constant below $2.3\cdot10^{-11}$ and a midpoint displacement below $1.61\cdot10^{-14}$. The radius is $5\cdot10^{-14}$, so the fixed point lies strictly inside.
\section{Radial equations and cyclic shifts of the masses}\label{sec:circle}

\subsection{Angular minimization}

We turn to Theorem~\ref{thm:circle}. Put the center of the circle at the origin and write $q_i=R(\cos\theta_i,\sin\theta_i)$, where $R>0$. Let $\theta_{ij}$ be the representative of $\theta_j-\theta_i$ in $(0,2\pi)$. For $0<t<2\pi$ define
\[
 d(t)=2R\sin(t/2),\qquad K_s(t)=V_s(d(t)).
\]
The radial and tangential projections of \eqref{CC} give, respectively,
\begin{equation}\label{rows0}
 \sum_{j\ne i}m_j d(\theta_{ij})^{-s}=C=2\lambda R^2,\qquad
 \sum_{j\ne i}m_jK'_s(\theta_{ij})=0 .
\end{equation}
Here we used $(q_i-q_j)\cdot q_i=r_{ij}^2/2$ in the first equation. The second equation says that the angular energy $\sum_{i<j}m_im_jK_s(\theta_{ij})$ is stationary. We recall the convexity argument for a fixed cyclic order \cite[Lemma~3.1 and Thm.~3.2]{CHR14}. See also \cite[\S3]{Wu26b}. Since
\[
 K_s''(t)=\tfrac14 d(t)^{-s}\big(\csc^2(t/2)+s\cot^2(t/2)\big)>0
\]
the second variation $\sum_{i<j}m_im_jK_s''(\theta_{ij})(v_i-v_j)^2$ vanishes only for a common rotation. On the chamber $\theta_1=0<\theta_2<\cdots<\theta_n<2\pi$ the energy is strictly convex, so any critical point is its unique minimum. For equal masses the regular polygon satisfies both equations in \eqref{rows0} by symmetry. Its center of mass is the origin. It therefore suffices to prove equality of the masses. At $s=0$ the radial equation gives $M-m_i=C$, settling the logarithmic case. See \cite[Corollaries~3.3--3.4]{CHR14}.

\subsection{Cyclic shifts and the cases of three and four bodies}

Suppose $s>0$. Put $w_i=m_i/M$, $B_{ii}=0$ and $B_{ij}=\sin^{-s}(\theta_{ij}/2)$ for $i\ne j$. Thus $Bw=c_0\one$, where $\one$ is the all-ones vector and $c_0=C(2R)^s/M$. Following Wang~\cite[Corollaries~8--9]{Wan23}, we show that any cyclic shift $v$ of $w$ or of its reversal satisfies
\begin{equation}\label{shift}
 (v-w)^t B(v-w)=v^t Bv-w^t Bw\ge0 .
\end{equation}
Indeed, $(v-w)^tBw=0$ since $\sum_i v_i=\sum_i w_i$. Permuting the masses at the given angles is equivalent to reassigning the angles to the original masses. A cyclic shift preserves the order. For the reversed order also reflect all the angles. Up to a common positive factor the quadratic forms are the angular energies, so minimality proves the inequality.

For three bodies we can interchange any two masses, and for four we can interchange either pair of opposite masses while fixing the other pair. The transposition of $i,j$ makes the left side of \eqref{shift} equal to $-2B_{ij}(w_i-w_j)^2$, so $w_i=w_j$. This settles the case $n=3$. For $n=4$ the masses alternate, say $a,b,a,b$. A square is angularly stationary for these masses. Uniqueness forces the given points to form a square, and the radial equations give $(2\cdot 2^{s/2}-1)(a-b)=0$. Thus $a=b$.

\subsection{An explicit range for each number of bodies}

Consider the common row sum of the matrix on the regular polygon,
\[
 S_s(n)=\sum_{j=1}^{n-1}\sin^{-s}\frac{\pi j}{n}.
\]
\begin{prop}\label{small}
If $S_s(n)\le n$, then Theorem~\ref{thm:circle} holds. In particular it holds for
\[
 0\le s\le \frac{\log(n/(n-1))}{-\log\sin(\pi/n)} .
\]
\end{prop}
\begin{proof}
It suffices to consider $s>0$. Let $E=B-\one\one^t+I$. Its diagonal is zero and its off-diagonal entries are nonnegative, vanishing only at antipodal pairs. The graph of positive entries is connected, since removing a matching from the complete graph on $n\ge3$ vertices leaves it connected. For a positive vector $y$ and any real vector $z$, expansion of squares gives
\begin{equation}\label{gs}
 z^t(I-E)z=
 \sum_{i<j} E_{ij}y_i y_j
       \left(\frac{z_i}{y_i}-\frac{z_j}{y_j}\right)^2
 +\sum_i\frac{((I-E)y)_i}{y_i}z_i^2 .
\end{equation}
If $(I-E)y\ge0$, the right side is positive definite on $\one^\perp$. Indeed, vanishing of the first sum requires $z$ to be proportional to $y$. Since $I-E=\one\one^t-B$, the matrix $B$ is then negative definite on $\one^\perp$.

First apply this argument to the regular polygon, denoting the corresponding matrices by $B_*,E_*$. With $y=\one$ we have $(I-E_*)\one=(n-S_s(n))\one\ge0$. Write $w=\one/n+z$, $z\perp\one$. Then $w^tB_*w=S_s(n)/n+z^tB_*z\le1$. Using the regular polygon as a trial configuration with the prescribed masses gives
\[
 c_0=w^tBw\le w^tB_*w\le1 .
\]
Now apply \eqref{gs} to the actual configuration with $y=w$. We have $(I-E)w=(1-c_0)\one\ge0$, so $B$ too is negative definite on $\one^\perp$. A cyclic shift by one place in \eqref{shift} forces $v=w$. All the masses are therefore equal. The explicit range follows from $S_s(n)\le(n-1)\sin^{-s}(\pi/n)$.
\end{proof}
For fixed $n$, $S_s(n)$ increases strictly from $n-1$ to infinity. Its intersection with $n$ marks the limit of this sum-of-squares argument. Wang~\cite[Thm.~1]{Wan23} proves the stronger sufficient condition $S_s(n)/n\le1+s/4$. For example,
\[
  1<S_1(6)/6=5/6+2\sqrt3/9<5/4 .
\]
Thus Wang's condition covers this example. Failure of our test has no implication for the existence of an irregular solution.

\subsection{Masses on a prescribed regular polygon}\label{sec:regular}

For $n\ge4$ Wang~\cite[Thm.~1]{Wan19} proves equality of the masses on a regular polygon for $s\ge0$ even when the center of mass is not prescribed. For three bodies an equilateral triangle is central for arbitrary positive masses, but its center of mass coincides with its circumcenter only for equal masses. We retain the centering hypothesis and give a Fourier argument. Its integral kernel \cite[Lemma~3.1]{Wu26b} also gives the continuous row sum in Section~\ref{sec:comp}. For $s>0$ put
\[
 \dd\mu_s(\xi)=\frac{2^{s-1}}{\pi\Gamma(s)}
   |\Gamma(s/2+i\xi)|^2\dd\xi\qquad(\xi\in\R).
\]
This is a probability measure and
\begin{equation}\label{beta}
 \sin^{-s}(t/2)=\int_\R\cosh(\xi(\pi-t))\dd\mu_s(\xi),\qquad 0<t<2\pi .
\end{equation}
To see this, take the Fourier transform of $\cosh^{-s}(x/2)$. With $u=e^x$ the beta integral gives $2^s|\Gamma(s/2+i\xi)|^2/\Gamma(s)$. Fourier inversion at $x=0$ gives the total mass one. Continuing to $x=i(\pi-t)$ and using evenness gives \eqref{beta}. By Stirling's estimate the density is $O((1+|\xi|)^{s-1}e^{-\pi|\xi|})$. This justifies analytic continuation in $|\operatorname{Im}x|<\pi$ and differentiation under the integral for $0<t<2\pi$.

On the regular polygon the matrix in the tangential equations is circulant. Let $t_j=2\pi j/n$, $\omega=2\pi l/n$, where $0<l<n/2$ is an integer. For $\xi>0$ put $r=e^{-2\pi\xi/n}$. Pairing $j$ with $n-j$ and summing a geometric progression gives
\[
 \sum_{j=1}^{n-1}\sinh(\xi(\pi-t_j))\sin(j\omega)
 =e^{\pi\xi}\frac{(1-r^n)r\sin\omega}{1-2r\cos\omega+r^2}>0 .
\]
Differentiate \eqref{beta}. The sum is odd in $\xi$, so its product with $\xi$ is even. Multiplication of the sum by $\xi(2R)^{-s}/s$ and integration with respect to $\mu_s$ show that $-\sum_{j=1}^{n-1}K_s'(t_j)\sin(j\omega)>0$. Thus the tangential matrix has no zero eigenvalue at these frequencies or their conjugates. Apart from the constant mode, only the alternating mode for $n=2p$ can remain. The eigenvalue of $B$ at this mode is
\[
2\sum_{j=1}^{p-1}(-1)^j\sin^{-s}(\pi j/n)+(-1)^p<0  .
\]
Indeed, the terms alternate in sign, starting with a negative term, and decrease strictly in absolute value. The antipodal term $j=p$ occurs only once and thus has half the weight of a paired term. Since $Bw$ is constant, the alternating component of $w$ vanishes. Together with the logarithmic case, this proves equality of the masses on a regular polygon for all $s\ge0$.

\section{The Newtonian case for all \texorpdfstring{$n\ge3$}{n at least three}}\label{sec:newton}

Take $A=3$. Wu~\cite{Wu26a} chooses an extremal pair of neighbors and compares the points on two half-lines. His first argument uses a bound of $7/10$ and a periodic correction. The later version \cite[\S4, especially Thm.~4.11]{Wu26b} uses the endpoint $2/3$ and convexity. We follow that approach up to the last comparison. Our estimate first cancels a common term, so the period disappears from the upper bound. Lemma~\ref{lem:deficit} then replaces the evaluation involving $\zeta(2)$ and $\log 2$ by a telescoping sum.

\subsection{Choosing an adjacent pair}

Normalize the circle to have center zero and radius one. Put $q_i=(\cos\theta_i,\sin\theta_i)$, $T_i=(-\sin\theta_i,\cos\theta_i)$ and
\[
 h(t)=\frac1{2\sin(t/2)},\qquad 0<t<2\pi .
\]
Arguments of $h,h'$ are taken modulo $2\pi$ in $(0,2\pi)$. Using $(q_j-q_i)\cdot q_i=-|q_j-q_i|^2/2$, $(q_j-q_i)\cdot T_i=\sin(\theta_j-\theta_i)$ and $h'(t)=-\sin(t)/(2\sin(t/2))^3$, we obtain
\begin{equation}\label{rows}
 \sum_{j\ne i}m_jh(\theta_j-\theta_i)=2\lambda,\qquad
 \sum_{j\ne i}m_jh'(\theta_j-\theta_i)=0.
\end{equation}
Number the points in cyclic order and write $\Delta_i$ for the angular gap from $i$ to $i+1$. Every $\Delta_i$ is less than $\pi$. Otherwise the points would lie in a closed semicircle, and some linear functional would be nonnegative at all of them and positive at least once, contrary to $\sum_i m_iq_i=0$.

Put $d_i=\min(\Delta_{i-1},\Delta_i)$. Choose a point maximizing $m_i/d_i$, give it index zero, and orient the circle so that its right gap is $\delta=d_0$. Taking $\delta$ and $m_0$ as the units of angle and mass, lift the points to a periodic set $\mathcal X\subset\R$ of period $L=2\pi/\delta$. The selected arc has endpoints with positions and masses
\[
          (x_0,\mu_0)=(0,1),\qquad (x_1,\mu_1)=(1,b).
\]
Each rescaled mass $\mu_i=m_i/m_0\le d_i/\delta$ is bounded by both adjacent gaps in these units. In particular $0<b\le1$, the interval $(0,1)$ is empty, the first gap to the left of zero is at least one, and the first gap to the right of one is at least $b$.

\subsection{A comparison on a half-line}
We give the half-line comparison from Wu's argument \cite{Wu26a,Wu26b}, including the conditions for equality.
\begin{lemma}[Half-line comparison]\label{lem:halfline}
Let $0=y_0<y_1<\cdots\to\infty$ and $a_i=y_i-y_{i-1}$. Assume $a_1\ge d>0$ and $0<p_i\le\min(a_i,a_{i+1})$ for all $i\ge1$. If $\phi$ is positive, decreasing, integrable and of class $C^2$ on $[d,\infty)$, with $\phi''>0$, then
\begin{equation}\label{mesh}
               \sum_{i\ge1}p_i\phi(y_i)\le d\sum_{j\ge1}\phi(jd).
\end{equation}
Equality holds if and only if $a_i=p_i=d$ for every $i\ge1$.
\end{lemma}
\begin{proof}
Extend $\phi$ to $[0,d]$ by its tangent line at $d$. Convexity, monotonicity and integrability imply that $\phi$ and $\phi'$ both tend to zero at infinity. Integrating twice gives
\[
 \phi(y)=\int_d^\infty(\tau-y)_+\phi''(\tau)\dd\tau\qquad(y\ge0).
\]
Define $R(x,h)=h\sum_{j\ge1}\phi(x+jh)$ and $V(x,h)=h\phi(x)+R(x,h)$. For fixed $x\ge0$, $R$ is strictly decreasing and $V$ is strictly increasing in $h>0$. To prove this, first use the function $(\tau-y)_+$ in place of $\phi(y)$. If $T=\tau-x>0$, set $k=\lfloor T/h\rfloor$. Then
\[
 R=hkT-\tfrac12h^2k(k+1),\qquad V=hT+R .
\]
On each open piece the derivatives in $h$ are $k[T-(k+1)h]\le0$ and $(k+1)(T-kh)\ge0$, respectively, and the expressions agree at the breakpoints. When $T\le0$ both functions vanish. For $0<h_1<h_2$ both comparisons are strict if $\tau>x+h_2$. Integration against $\phi''(\tau)\dd\tau$ gives the claim, with interchange of sums and integrals justified by nonnegativity.

If $a_{i+1}\ge a_i$, then $p_i\le a_i$ and monotonicity of $R$ give
\[
 p_i\phi(y_i)+R(y_i,a_{i+1})\le V(y_i,a_i)=R(y_{i-1},a_i).
\]
If $a_{i+1}<a_i$, the left side is at most $V(y_i,a_{i+1})<V(y_i,a_i)$. The inequality thus holds for every $i$, with equality precisely when $p_i=a_i=a_{i+1}$. Summing from $1$ to $k$ gives
\[
 \sum_{i=1}^kp_i\phi(y_i)+R(y_k,a_{k+1})\le R(0,a_1)\le R(0,d).
\]
The remainder is bounded by $\int_{y_k}^\infty\phi(t)\dd t$, which tends to zero. Equality in \eqref{mesh} forces $a_1=d$ and every nonnegative difference in the sum to vanish. Hence $p_i=a_i=d$ for all $i$. Conversely, substitution gives equality.
\end{proof}
We apply Lemma~\ref{lem:halfline} to distances measured leftward from zero with $d=1$, and rightward from one with $d=b$. Comparing the two sides with their respective equally spaced sequences retains both the mass ratio $b$ and the equality conditions.

\subsection{Equations at the endpoints}

To express the chord kernel as a sum over the line, put
\[
 w(\sigma)=\tanh(L\sigma/2),\quad k(t)=\int_0^\infty w(\sigma)e^{-t\sigma}\dd \sigma,\quad U(t)=-k'(t).
\]
Since $w(\sigma)\le L\sigma/2$, we have $k(t)\le L/(2t^2)$ and $U(t)\le L/t^3$ for $t>0$. For $0<t<L$, summing the exponential over all periods gives
\[
 \sum_{\nu\in\mathbb Z}k(|t+\nu L|)
 =\int_0^\infty\frac{e^{-t\sigma}+e^{-(L-t)\sigma}}{1+e^{-L\sigma}}\dd \sigma
 =\frac{\pi}{L}\csc\frac{\pi t}{L}
 =\delta h(\delta t).
\]
For the second equality use $v=e^{-L\sigma}$, invert the variable in the second term and apply Euler's integral $\int_0^\infty v^{a-1}(1+v)^{-1}\dd v=\pi/\sin(\pi a)$ with $a=t/L$. The bounds on the kernels justify termwise differentiation on compact subintervals of $(0,L)$.

In the potential $\sum_{y\in\mathcal X\setminus\{x\}}\mu_y k(|y-x|)$ at $x$ we omit only $x$ itself. The other periodic copies of the same body contribute $\mu_x S$, where
\[
 S=2\sum_{\nu\ge1}k(\nu L)=2\int_0^\infty\frac{\dd \sigma}{e^{L\sigma}+1}.
\]
Their tangential contributions cancel in pairs. Thus \eqref{rows} says that the potential on the line at each $x$ equals a common constant plus $\mu_x S$, and that the sums weighted by $U$ on either side of $x$ agree. For a test function $F$ set
\[
 \LL F=\sum_{x<0}\mu_xF(-x),\quad
 \RR F=\sum_{x>1}\mu_xF(x-1),\quad F_+(t)=F(t+1),
\]
where the sums range over the indicated points of $\mathcal X$. Define
\[
 u=U(1),\quad D=k(1)+S,\quad \mathcal D=k-k_+,\quad \mathcal K_1=\mathcal D-U_+,\quad \mathcal K_2=U-\mathcal D .
\]
Subtract the potential at one from the potential at zero. The marked pair contributes $(b-1)k(1)$ and the other points contribute $\LL \mathcal D-\RR \mathcal D$. Together with the tangential equations at zero and one this gives
\[
 \LL \mathcal D-\RR \mathcal D=(1-b)D,\quad \LL U-\RR U_+=bu,\quad \RR U-\LL U_+=u.
\]
Combining the three identities, we obtain
\begin{equation}\label{forces}
 \LL \mathcal K_1+\RR \mathcal K_2=u+(1-b)D,\qquad \LL \mathcal K_2+\RR \mathcal K_1=bu-(1-b)D.
\end{equation}
Since $w(\sigma)=1-2/(e^{L\sigma}+1)$,
\[
 1-u=2\int_0^\infty\frac{\sigma e^{-\sigma}}{e^{L\sigma}+1}\dd \sigma,\qquad
 D-1=2\int_0^\infty\frac{1-e^{-\sigma}}{e^{L\sigma}+1}\dd \sigma.
\]
It follows that $0<u<1<D$ and $D-1\ge1-u$, using $e^\sigma\ge1+\sigma$.

\subsection{A lower bound on the neighboring mass ratio}

The Laplace densities of $\mathcal K_1$ and $\mathcal K_2$ are $wp_1$ and $wp_2$, respectively, where
\[
 p_1(\sigma)=1-(1+\sigma)e^{-\sigma},\qquad p_2(\sigma)=\sigma-1+e^{-\sigma}.
\]
Both are positive for $\sigma>0$. Also $(p_2-p_1)'=p_1$ and $p_2(0)=p_1(0)$, so $H=\mathcal K_2-\mathcal K_1$ has strictly positive density. In particular $H$ is positive, decreasing and strictly convex. Replacing $w$ by one gives the upper bounds
\[
 \mathcal K_1^\infty(t)=\frac1{t(1+t)^2},\quad \mathcal K_2^\infty(t)=\frac1{t^2(1+t)},\quad
 H_\infty(t)=\frac1{t^2(1+t)^2}.
\]
In the second equation of \eqref{forces} the left side is positive. Thus $bu>(1-b)D$, which gives $b>1/2$. Subtracting the equations yields
\[
 (1-b)(u+2D)=\RR H-\LL H<\RR H\le b\sum_{j\ge1}H(jb).
\]
The last inequality follows from Lemma~\ref{lem:halfline}. Since $u+2D\ge3$ and $H\le H_\infty$, multiplication by $b$ gives
\[
 3b(1-b)<\sum_{j\ge1}\frac1{j^2(1+jb)^2}.
\]
If $1/2<b\le2/3$, the left side is at least $2/3$, while the right side is at most
\[
 \frac49+\frac14\left(\frac14+\int_2^\infty x^{-2}\dd x\right)
 =\frac{91}{144}<\frac23.
\]
Hence $b>2/3$.

For the final comparison, including the equality case $b=1$, put $f=\mathcal K_1-\mathcal K_2/4$ and $g_L=\mathcal K_2-\mathcal K_1/4$. The density of $g_L$ is positive for $\sigma>0$. We use $f$ only on the left, where we need $f(t)>0$, $f'(t)<0$ and $f''(t)>0$ for $t\ge1$. Let $p=p_1-p_2/4$. Then
\[
 4p=5-\sigma-(5+4\sigma)e^{-\sigma},\qquad 4p'=-1+(1+4\sigma)e^{-\sigma}.
\]
The function $(1+4\sigma)e^{-\sigma}$ increases from one to its maximum and then decreases to zero. Consequently $p$ increases from zero and then decreases to $-\infty$, with a unique positive zero $\sigma_*$. Moreover,
\[
 \int_0^\infty \sigma^3e^{-\sigma}p(\sigma)\dd \sigma
 =\tfrac14(5\cdot 3!-4!-5\cdot 3!/2^4-4\cdot4!/2^5)=\tfrac9{32}.
\]
For $t\ge1$ the function $v_t(\sigma)=w(\sigma)e^{-(t-1)\sigma}/\sigma$ is decreasing since $\tanh z$ is concave for $z\ge0$ and vanishes at zero. Thus $(v_t(\sigma)-v_t(\sigma_*))p(\sigma)\ge0$, giving
\[
 f''(t)=\int_0^\infty v_t(\sigma)\sigma^3e^{-\sigma}p(\sigma)\dd \sigma
       \ge \tfrac9{32}v_t(\sigma_*)>0 .
\]
As $f$ and $f'$ both tend to zero at infinity, this implies the other two strict inequalities. The bounds $\mathcal K_1^\infty,\mathcal K_2^\infty$ also give integrability of both comparison kernels on the respective half-lines.

\subsection{The strict comparison and its equality case}

Subtract a quarter of the second equation in \eqref{forces} from the first. Apply \eqref{mesh} on each side of the selected arc to get
\begin{equation}\label{mix}
 (1-b/4)u+\tfrac54(1-b)D
 =\LL f+\RR g_L\le\sum_{j\ge1}f(j)+b\sum_{j\ge1}g_L(jb).
\end{equation}
Since $f(j)+g_L(j)=\tfrac34(U(j)-U(j+1))$, the sum of these terms is $3u/4$. Suppose $b<1$. Subtract $3u/4$ from both sides of \eqref{mix}. The difference on the right is
\[
 \int_0^\infty w(\sigma)\bigl(p_2(\sigma)-p_1(\sigma)/4\bigr)
          \left(\frac b{e^{b\sigma}-1}-\frac1{e^\sigma-1}\right)\dd \sigma .
\]
The parenthesis is positive because $x/(e^{x\sigma}-1)$ decreases for $x>0$. We obtain an upper bound by replacing $w$ by one. This changes $g_L$ into $g(t)=(3t+4)/(4t^2(1+t)^2)$. Dividing by $1-b$ and using $u+5D\ge6$ gives
\begin{equation}\label{necessary}
 \frac32\le\frac{u+5D}{4}\le\sum_{j\ge1}\frac{b\,g(jb)-g(j)}{1-b}.
\end{equation}
The next estimate closes the argument independently of the period $L$.

\begin{lemma}[A rational deficit]\label{lem:deficit}
Let $g(t)=(3t+4)/(4t^2(1+t)^2)$ for $t>0$. For $2/3\le b<1$,
\[
 \sum_{j\ge1}\frac{b\,g(jb)-g(j)}{1-b}\le\frac32-\frac3{400}.
\]
\end{lemma}
\begin{proof}
Let $h_j(x)=xg(jx)$. The identity
\[
 4j^2h_j(x)=\frac{3}{x(1+jx)}+\frac1{x(1+jx)^2}
\]
shows that $h_j$ is convex, since a product of positive decreasing convex functions is convex. Put $\beta=2/3$. For $\beta\le b<1$, convexity and reduction to a common denominator give
\begin{align*}
 \frac{h_j(b)-h_j(1)}{1-b}
 &\le \frac{h_j(\beta)-h_j(1)}{1-\beta}\\
 &=\frac32\left(\frac1{j^2}-\frac1{(j+1)^2}\right)
       -\frac{3j}{4(j+1)^2(2j+3)^2}.
\end{align*}
The first term sums to $3/2$. The subtracted terms are positive, and the first alone equals $3/400$. This proves the bound.
\end{proof}
Lemma~\ref{lem:deficit} contradicts \eqref{necessary}, so $b=1$.

\begin{proof}[Conclusion of the Newtonian case]
Return to \eqref{mix} before division by $1-b$. Both sides now equal $3u/4$. The two half-line comparisons have nonnegative differences, so both are equalities. Lemma~\ref{lem:halfline} forces every mass and spacing on either side to be one. Thus $\mathcal X=\mathbb Z$. The period $L$ is an integer, and $[0,L)$ contains $n$ points. Hence $L=n$ and every original angular gap is $2\pi/n$. Conversely, for a regular polygon of equal masses, reflection symmetry cancels the tangential forces and rotational symmetry gives identical radial components.
\end{proof}
\section{Two comparisons for general exponents}\label{sec:comp}

We return to $s=A-2>0$ and the notation of Section~\ref{sec:circle}. The cyclic and trial comparisons follow Wu~\cite[Props.~3.3, 3.6 and Lemmas~3.4--3.5]{Wu26b}. The weighting by a power of the mass in the first comparison comes from \cite[\S9]{Wu26b}. Let $P=s+1$, $Q=(2R)^{-s}$ and $w_i=m_i/M$. Write $\EU$ for the uniform average over the $n$ indices and $\EW$ for the average with weights $w_i$. Inside an expectation $m$ denotes the function $i\mapsto m_i$, and similarly for other indexed quantities.

\subsection{A lower bound by cyclic distance}

Fix $j\in\{1,\ldots,n-1\}$. Let $\alpha_i=\theta_{i,i+j}/2$, with indices taken cyclically and dependence on $j$ understood. Each consecutive gap occurs $j$ times, so $\sum_i\alpha_i=j\pi$. For $r\ge0$ multiply the radial equation at $i$ by $m_i^r$ and sum over $i$. Averaging over both orientations of each pair gives
\[
 \frac C Q\sum_i m_i^r
 =\sum_{j=1}^{n-1}\sum_{i=1}^{n}
 \frac{a_{i,j}}{\sin^s\alpha_i},\qquad
 a_{i,j}=\frac{m_i^r m_{i+j}+m_{i+j}^r m_i}{2}.
\]
H\"older's inequality and concavity of the sine on $[0,\pi]$ give
\[
 \sum_i\frac{a_{i,j}}{\sin^s\alpha_i}
 \ge \frac{(\sum_i a_{i,j}^{1/P})^P}{(\sum_i\sin\alpha_i)^s}
 \ge \frac{(\sum_i a_{i,j}^{1/P})^P}{(n\sin(j\pi/n))^s}.
\]
Suppose that every mass pair $x,y$ satisfies
\begin{equation}\label{scalarpair}
 \left(\frac{x^r y+y^r x}{2}\right)^{1/P}
\ge \frac{x^t+y^t}{2},\qquad t=\frac{1+r}{P} .
\end{equation}
Then $\sum_i a_{i,j}^{1/P}\ge n\EU m^t$ for each $j$. Summation yields
\begin{equation}\label{lower}
 \frac{C}{Q S_s(n)}\ge\frac{(\EU m^t)^P}{\EU m^r}.
\end{equation}
For $r=0$, concavity of $x^{1/P}$ gives \eqref{scalarpair} without any restriction on the masses.

\subsection{An upper bound from trial angles and masses}

Choose trial angles $\varphi_i$ in the same cyclic order and positive trial masses $v_i$. Define $\varphi_{ij}$ as for $\theta_{ij}$ and set
\[
 Z=\sum_{i\ne j} v_iv_j d(\varphi_{ij})^{-s},\qquad
 \pi_{ij}=\frac{m_i m_j d(\theta_{ij})^{-s}}{MC}\quad(i\ne j).
\]
By the radial equation, $\pi$ is a probability distribution on ordered pairs of distinct indices and both its marginals equal $w$. Applying Jensen's inequality to the logarithm of the mean of $v_iv_jd(\varphi_{ij})^{-s}/(m_im_jd(\theta_{ij})^{-s})$ under $\pi$ gives
\[
 \log\frac Z{MC}
 \ge 2\EW\log(v/m)-
 s\sum_{i\ne j}\pi_{ij}\big[\log d(\varphi_{ij})-\log d(\theta_{ij})\big].
\]
Strict concavity of $\log d$ bounds the bracket from above by $(\log d)'(\theta_{ij})(\varphi_{ij}-\theta_{ij})$. Choose lifts of both sets of angles in the same order. Then $\varphi_{ij}-\theta_{ij}=(\varphi_j-\theta_j)-(\varphi_i-\theta_i)$. Since $K_s'=-d^{-s}(\log d)'$, the weighted sum of these linear terms vanishes by the tangential equations. Consequently
\begin{equation}\label{upper}
 C\le \frac Z M \exp\big(2\EW\log(m/v)\big).
\end{equation}
\subsection{Arcs proportional to the masses}\label{sec:arcs}

Partition the circle into successive arcs of angular widths $2\pi w_i$. Take their midpoints as the angles $\varphi_i$. For real $N>1$ define
\begin{equation}\label{contS}
 S_s(N)=\int_\R
 \frac{\sinh(\pi\xi(1-1/N))}{\sinh(\pi\xi/N)}\dd\mu_s(\xi).
\end{equation}
At $\xi=0$ the quotient has limiting value $N-1$. The decay of the density in \eqref{beta} ensures convergence. We now check agreement with the earlier row sum at integer arguments.

For a fixed $\xi$ let
\[
 K_{ij}=\cosh(\xi(\pi-\varphi_{ij}))\quad(i\ne j),\qquad
 a_i=\frac{\sinh(\pi\xi w_i)}{\pi\xi},\qquad
 b_i=\frac{\sinh(\pi\xi(1-w_i))}{\sinh(\pi\xi w_i)},
\]
using continuous values at zero. Measure $t$ forward from the midpoint $\varphi_i$. Integrate $\cosh(\xi(\pi-t))$ over each of the other arcs against $\dd t/(2\pi)$. Arc $j$ contributes $K_{ij}a_j$ and their union is $[\pi w_i,2\pi-\pi w_i]$. Hence
\[
 \sum_{j\ne i}K_{ij}a_j=a_i b_i .
\]
For $w_i=1/n$ all the $a_i$ are equal. Integrating with \eqref{beta} verifies \eqref{contS} at the integers. For arbitrary widths, use $2v_iv_j\le v_i^2 a_j/a_i+v_j^2 a_i/a_j$ and then integrate to obtain
\[
 \sum_{i\ne j}v_iv_jK_{ij}\le\sum_i v_i^2 b_i,\qquad
 Z\le Q\sum_i v_i^2 S_s(1/w_i).
\]
With $v_i=\sqrt{m_i/(Q S_s(1/w_i))}$ this yields $Z\le M$, and \eqref{upper} gives
\begin{equation}\label{cellupper}
 C\le Q\exp\!\left(\EW\log\big(m_i S_s(1/w_i)\big)\right).
\end{equation}
Centering and the strict triangle inequality give $m_iR=|\sum_{j\ne i}m_j q_j|<(M-m_i)R$, so $1/w_i>2$. The comparisons allow arbitrary variation among neighboring masses. To make \eqref{lower} and \eqref{cellupper} incompatible for unequal masses we will need bounds on mass ratios and on the variation of $S_s$ with its real argument.

\subsection{Two scalar inequalities}

We give elementary proofs of the two estimates in \cite[Lemma~9.1]{Wu26b} on the domains used here. The second estimate there also allows arbitrarily negative $X$.
\begin{lemma}\label{simple}
Let $P\ge11/4$, $r=1/5$ and $t=(1+r)/P$. For $x,y>0$ with $1/20\le x/y\le20$, inequality \eqref{scalarpair} holds. Also, if $\eta(z)=e^z-1-z$, then for $0<|X|\le\log16$ we have
\begin{equation}\label{etabound}
 P\eta((1-t)X)>\eta((1-r)X).
\end{equation}
\end{lemma}
\begin{proof}
Put $u=|\log(x/y)|$. Cancel $(xy)^{t/2}$ in \eqref{scalarpair} and take logarithms. The desired inequality becomes
\[
 \log\cosh(2u/5)\ge P\log\cosh(3u/(5P)).
\]
Since $\log\cosh$ is convex and vanishes at zero, the right side is nonincreasing in $P$. It suffices to take $P=11/4$. Let $a=2/5$ and $b=3/(5P)$. The derivative of the difference is $a\tanh(au)-(3/5)\tanh(bu)$. For $u>0$,
\[
 \frac{\dd}{\dd u}\log\frac{\tanh(au)}{\tanh(bu)}
 =\frac{2a}{\sinh(2au)}-\frac{2b}{\sinh(2bu)}<0 ,
\]
since $a>b$ and $\sinh z/z$ increases on the positive half-line. Thus the derivative can change sign only from positive to negative, and the minimum occurs at an endpoint. There is equality at $u=0$. At $u=\log20$, clearing powers reduces the claim to
\[
 2^7(20^{1/5}+20)^4>(1+20^{24/55})^{11}.
\]
This follows from $(91/50)^5<20$, $(37/10)^{55}>20^{24}$ and $2^7(91/50+20)^4>(1+37/10)^{11}$.

For \eqref{etabound} the left side increases with $P$ because $1-t$ increases and $\eta$ increases strictly along either ray from zero. Again take $P=11/4$, and write $c=31/55$, $d=4/5$. If $X<0$, use $\eta(z)=z^2\int_0^1(1-v)e^{vz}\dd v$, $c<d$ and $Pc^2>d^2$. If $X>0$, the ratio $\eta(dX)/\eta(cX)$ increases with $X$. Indeed, the ratios of corresponding coefficients of the two power series are $(d/c)^j$, strictly increasing for $j\ge2$. After differentiating the quotient and pairing $(i,j)$ with $(j,i)$ in the numerator, each pair with $i>j$ makes a positive contribution. We need only check $X=\log16$. There the difference of the two sides is
\[
 \frac{11}{4}16^{31/55}-16^{4/5}-\frac74-\frac34\log16
 >\frac{11}{4}\cdot\frac{477}{100}-\frac{46}{5}-\frac74-\frac34\cdot\frac{14}{5}
 =\frac{27}{400}.
\]
The rational bounds follow from $(477/100)^{55}<16^{31}$, $(46/5)^5>16^4$ and $e^{7/10}>2$. For the last inequality the exponential series through the cubic term suffices.
\end{proof}
\section{Deductions from Wu's estimates by exponent range}\label{sec:range}

For $n\ge5$ and $s>0$ the following deductions rely on Wu's classification in the first row of the table and on his estimates in the other three rows. All references to \cite{Wu26b} use version~2, with $\alpha=s$. We assume positive masses on a centered circle and use the radial constant $C$ of \eqref{rows0} and the actual chord lengths. Thus $Q=(2R)^{-s}$ and the ordered sum $Z$ in \eqref{upper} already includes Wu's scale factor $Q_R$. The following list identifies the inputs from \cite{Wu26b} beyond the comparisons just proved.
\begin{center}
\begin{tabular}{lll}
\toprule
Range of $s$ & Results in \cite{Wu26b} & Input\\
\midrule
$(0,1]$, $[1,7/4]$ & Thms.~4.11, 7.9 & Classification\\
$[7/4,2]$ & Lemma~5.2, Thm.~8.1 & Curvature and mass ratio\\
$[2,4]$ & Thm.~8.1, Lemmas~11.2--11.3 & Mass ratio and entropy\\
$[4,\infty)$ & Thm.~12.1, Lemma~12.2, Prop.~13.1 & Trial comparison and bounds\\
\bottomrule
\end{tabular}
\end{center}
The four rows refer, respectively, to Sections~4 and~7, Sections~5 and~8, Sections~8 and~11, and Sections~12 and~13 of \cite{Wu26b}.

\subsection{Exponents up to \texorpdfstring{$7/4$}{7/4}}

For $0<s\le1$ we invoke the adjacent-pair comparison in \cite[\S\,4, Theorem~4.11]{Wu26b}. For $1\le s\le7/4$ we invoke the comparison at consecutive bodies and the return argument in \cite[\S\,7, Theorem~7.9]{Wu26b}. Here we use the classification conclusions themselves. In each range, positive masses satisfying \eqref{rows0} and the centering condition must be equal and the polygon regular. Proposition~\ref{small} and Section~\ref{sec:newton} supply separate proofs when $S_s(n)\le n$ or $s=1$.

\subsection{Exponents from \texorpdfstring{$7/4$}{7/4} to two}
We follow the proof of \cite[Thm.~9.2]{Wu26b}. Write $q=\min_i m_i/\max_i m_i$. For $7/4\le s\le2$ we use two results from \cite[\S\S\,5 and 8, Lemma~5.2 and Theorem~8.1]{Wu26b}. The function $x\mapsto\log S_s(e^x)-sx$ is concave and nondecreasing for $e^x\ge2$, and $q>1/16$. With $r,t$ as in Lemma~\ref{simple}, $P\ge11/4$ and all mass pairs satisfy \eqref{scalarpair}.

Put $G=\exp(\EW\log m)$, $\tau=nG/M$, $X_i=\log(G/m_i)$ and $K_b=\EW e^{bX}$. Then $\log\tau=\sum_i w_i\log(nw_i)\ge0$ by convexity of $u\log u$. Also $\EW X=0$ and $\EW\log(1/w_i)=\log(n/\tau)$. In particular $2<n/\tau\le n$. Applying concavity and then monotonicity to \eqref{cellupper} gives
\[
 \frac{C}{Q}\le G S_s(n/\tau)\le G S_s(n)\tau^{-s}.
\]
Since $\EU m^a=G^a K_{1-a}/\tau$ for every real $a$, the lower bound \eqref{lower}, with $tP-r=1$ and $P-1=s$, implies
\[
 K_{1-t}^P\le K_{1-r}.
\]
On the other hand, if the masses are unequal, then $|X_i|\le\log16$ and some $X_i$ is nonzero. By \eqref{etabound} and $\EW X=0$,
\[
 K_{1-t}^P\ge1+P(K_{1-t}-1)
 =1+P\EW\eta((1-t)X)>1+\EW\eta((1-r)X)=K_{1-r}.
\]
This contradiction proves equality of the masses.

\subsection{Exponents from two to four}

For $2\le s\le4$ keep $r=1/5$, $t=(1+r)/P$ and put $\ell=1/t$, $\beta=(s-2)/2$ and $u_i=nw_i$. By \cite[\S\,8, Theorem~8.1]{Wu26b}, $q>1/(5s)$, so $u_i\ge q>1/(5s)$. Since $5s\le20$, Lemma~\ref{simple} applies to all mass pairs. As $t\ge r$, the power mean inequality gives $\EU u^r\le(\EU u^t)^{r/t}$. Combine \eqref{lower} and \eqref{cellupper}, cancel $M/n$ and use $P-r/t=1/t$ to obtain
\begin{equation}\label{entro}
 \ell\log \EU u^{1/\ell}\le \EW\log\frac{u_i S_s(n/u_i)}{S_s(n)} .
\end{equation}
Define
\[
 j_\beta(u)=(s-1)u\log u-\beta u\log((1+u^2)/2)-(1+\beta)(u-1).
\]
We use two further inputs from \cite[\S\,11, Lemmas~11.2 and 11.3]{Wu26b}. First, there is a constant $a$ depending only on $s,n$ such that for $z=1/u_i$ (so $nz>1$),
\[
 \log\frac{S_s(nz)}{S_s(n)}
 \le 2\log z+\beta\log((1+z^2)/2)+a(z-1),
\]
with strict inequality for $z\ne1$. Second, whenever $\EU u=1$ and $u_i\ge1/(5s)$, we have
\[
 \ell\log\EU u^{1/\ell}+\EU j_\beta(u)\ge0 .
\]
Suppose the masses are unequal. Take the $w$-average of the first estimate at $z=1/u_i$. Since $\EW(1/u-1)=0$, $\EW f=\EU(uf)$ and $1+2\beta=s-1$, the right side of \eqref{entro} is strictly less than
\[
 \EU\big[-(s-1)u\log u+\beta u\log((1+u^2)/2)\big]=-\EU j_\beta(u).
\]
This contradicts the second estimate.

\subsection{Exponents at least four}

For $s\ge4$, the bounds from \cite[\S\,12, Theorem~12.1 and Lemma~12.2]{Wu26b} give $q>1/5$ and $w_i<1/4$. In particular $nw_i>1/5$. For the arc midpoints from Section~\ref{sec:arcs}, take the trial masses with the positive choice $c(y)>0$,
\[
 v_i=\sqrt{w_i}\,c(w_i)\sin^{s/2}(\pi w_i),\qquad
 c(y)^{-2}=\frac{(1-y^2)(1+11y^2)}{45}\left(\frac{\sin(\pi y)}{y}\right)^4 .
\]
For unequal masses the strict comparison in \cite[\S\,13, Proposition~13.1]{Wu26b} gives
\[
 Q S_s(n)(\EU m^{1/P})^P
 >\frac Z M\exp(2\EW\log(m/v)).
\]
This contradicts \eqref{lower} with $r=0$ and \eqref{upper}, which bound $C$ from below and above by the left and right sides, respectively.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:circle}]
With the cited inputs the preceding ranges exhaust $s>0$ and force equality of the masses. Section~\ref{sec:circle} covers $s=0$ and the smaller polygons. Angular uniqueness gives regularity, and the converse follows by symmetry.
\end{proof}

\subsection*{Scope of the argument}

Wu \cite{Wu26b} states the full classification in Problem~12. We have used the low and intermediate exponent classifications, mass ratio bounds, curvature estimate for the continuous row sum, entropy inequality and high-exponent comparison with trial masses from that work. We do not reprove all of these estimates here. Without those inputs the arguments here still prove Theorem~\ref{thm:kite} and establish Theorem~\ref{thm:circle} for $s=0$, $s=1$, $S_s(n)\le n$, $n\le4$, or points already known to form a regular polygon.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. Codex also helped adapt the interval calculations from the first review and check the endpoints and subdivision counts. The authors take full responsibility for the content.
\end{sloppypar}
\urlstyle{same}

\end{document}